\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Products of Dirichlet polynomials with one factor supported on a short interval},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\T}{\mathbb T}

\newcommand{\N}{\mathbb N}
\newcommand{\cH}{\mathcal H}
\newcommand{\cB}{\mathcal B}

\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\Ht}{\operatorname{ht}}

\newcommand{\Imag}{\operatorname{Im}}
\newcommand{\hf}[1]{\norm{#1}_{\cH^p}}

\makeatletter
\renewcommand*\l@section{\vskip3pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\Large\bfseries Products of Dirichlet polynomials with one factor\\[3pt]
supported on a short interval\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $a,b$ be nonzero complex sequences supported on the positive
integers up to $X$, and suppose that $a$ is supported on a dyadic
interval. We show that the logarithm of the largest possible ratio
\[
             \frac{\norm a_2\norm b_2}{\norm{a*b}_2},
       \qquad (a*b)_n=\sum_{d\mid n}a_d b_{n/d},
\]
has order $\log X/\log\log\log X$. The same order is attained by
two real sequences with identical absolute values supported on
$(X/2,X]$. Writing $L=\log X$, for logarithmic widths
$e^{-c L/\log L}\le W\le L$ of the first support we obtain
the order $L/\log(2+\log(L/W))$ for a sufficiently small
$c>0$. This also holds for the maximum modulus of the
coefficients and for every
fixed Hardy exponent $0<p\le\infty$ of the corresponding Dirichlet
polynomials. The lower bound for the product uses simultaneous
approximation of the phases of the small primes and a polynomial
inequality for the other primes. For the reverse bound we restrict
two powers of linear forms to the same interval by Fourier
inversion. We give applications to dilated trigonometric
polynomials and to irreducibility from values divisible by a
large prime or prime power.
\end{abstract}
\tableofcontents
\section{How small can a product be?}\label{sec:results}

Suppose we multiply two Dirichlet polynomials of length at most
$X$. If their coefficients have Euclidean norm one, then the
coefficients of the product have Euclidean norm at most
\[
             \max_{n\le X^2}\tau(n)^{1/2}=X^{o(1)}
\]
by Cauchy's inequality and the elementary divisor bound.
In the opposite direction the norm can be as small as a
negative power of $X$. Indeed, take the two polynomials
$(1+2^{-s})^k$ and $(1-2^{-s})^k$ with $k=\lfloor\log_2 X\rfloor$,
where $\log_2$ denotes logarithm to base two. Each squared norm is
$\binom{2k}{k}$, and the product $(1-4^{-s})^k$ has the same
squared norm. After normalization this gives a ratio of product
norm to input norms of order $X^{-1}(\log X)^{1/4}$.

The first factor in this example uses the full range of
logarithms. We ask how the answer changes if its indices lie in a
single dyadic interval. The change is substantial even if the
second factor is left unrestricted.

\subsect{Norms and support}
For a Dirichlet polynomial $P(s)=\sum_{n\le X}a_n n^{-s}$
write $\Ht(P)=\max_n |a_n|$. Its Bohr lift is the polynomial
\[
       \cB P(z)=\sum_{n\le X}a_n z^{v(n)},\qquad
       z^{v(n)}=\prod_{\ell \ {\rm prime}}z_\ell^{v_\ell(n)},
\]
where $v_\ell(n)$ is the exponent of $\ell$ in $n$. Use
\[
                   \hf P=\norm{\cB P}_{L^p(\T^{\pi(X)})}
\]
with normalized Haar measure on the product of unit circles.
Here $0<p\le\infty$ and the word norm includes the usual
quasi-norm when $p<1$. Extra unused variables do not change the
norm. We often denote the lift by the same letter as the
Dirichlet polynomial. Unique factorization gives
$\cB(PQ)=\cB(P)\cB(Q)$, and Parseval gives
$\norm{P}_{\cH^2}=\norm a_2$.

Let $L=\log X$ where $\log$ is natural. Say $P$ has width
at most $W$ if the numbers $\log n$ for $a_n\ne0$ lie in an
interval of length $W$. Write
\begin{equation}\label{eq:B}
                  R=L/W,\quad A=\log R,\quad B=\log(2+A),\quad 0<W\le L.
\end{equation}
For $N$ equal to $\norm{\cdot}_{\cH^p}$ or $\Ht$, put
\[
        C_N(X,W)=\sup_{P,Q}\frac{N(P)N(Q)}{N(PQ)},
\]
with both polynomials nonzero, of length at most $X$, and
only $P$ required to have width at most $W$.

\begin{thm}\label{th:main}
Fix $p_0>0$. There are positive constants $c_0,c,C$ and
$X_0$ depending only on $p_0$ with the following property.
For $X\ge X_0$ and
\begin{equation}\label{eq:range}
              \exp(-c_0 L/\log L)\le W\le L
\end{equation}
one has
\begin{equation}\label{eq:two}
                    cL/B\le\log C_N(X,W)\le CL/B
\end{equation}
simultaneously for $\Ht$ and $p_0\le p\le\infty$.
For the first inequality one pair suffices for all these
quantities. Its coefficients $a_n,b_n$ are real,
$|b_n|=a_n$ for every $n$, and both supports are contained
in $(Xe^{-W},X]$. The upper bound in \eqref{eq:two} holds
for all $0<W\le L$.
\end{thm}

For fixed positive $W$ the order in \eqref{eq:two} is
$L/\log\log L$. At $W=\exp(-L^{1/2})$ it is $L/\log L$.
In particular even support in an interval of relative length
$\exp(-\sqrt{\log X})$ allows a loss larger than every fixed
power of $\log X$. The loss is $X^{o(1)}$ if and only if $W=o(L)$.
At the other extreme $W\le1/X$ allows at most one index,
so $C_N(X,W)=1$. Indeed the logarithms of two distinct
positive integers up to $X$ differ by more than $1/X$.
The theorem gives the order of the logarithm of the ratio.
We give some information about its constants as well.

\begin{thm}\label{th:constants}
Suppose $A\to\infty$ and $A\log A=o(L)$.
For $N=\norm{\cdot}_{\cH^p}$, allowing $p$ to vary with $X$ in $[p_0,\infty]$,
\begin{equation}\label{eq:constants}
 2\log(\pi/2)\ \le\
 \liminf_{X\to\infty}\frac{\log C_N(X,W)}{L/B}
 \ \le\
 \limsup_{X\to\infty}\frac{\log C_N(X,W)}{L/B}
 \ \le\ 2\log 2 .
\end{equation}
For $N=\Ht$ the first inequality still holds, and all
three hold if $\log A=o(\log L)$.
For each $X,W$ we can use the same pair of real polynomials
on a common support in $(Xe^{-W},X]$ to give the first
bound throughout.
If we further require $|b_n|=a_n$, our construction gives
$\log 2$ in place of $2\log(\pi/2)$.
\end{thm}

For instance, take any fixed $W>0$. Then $B\sim\log\log L$
and \eqref{eq:constants} applies to all our quantities.
The two outer constants are about $0.903$ and $1.386$.
We do not know whether the normalized logarithm has a limit.

\subsect{The two estimates}
A degree bound alone would allow a loss exponential in $L$.
We apply it only to variables indexed by primes above a cutoff
$y$. Degree in these variables is at most $L/\log y$.
The remaining issue is that the two norms over those variables
might be large at different choices of the small prime phases.

One can move the first choice towards the second by the rotations
$\ell^{it}$. It takes time exponential in a function of $y$ to
do this for all the small primes at once. After removing a common
phase, the first polynomial has frequencies in $[0,W]$ in this
motion. We show that the cost in its logarithmic norm is small
enough if the time is a little shorter than $L/W$. This is where
the two logarithms of $L/W$ enter. Only the first factor needs
this control of its frequencies.

In the opposite direction we start with two linear forms that
are nearly orthogonal over a whole interval of relative rotations.
Taking high powers makes their product small. Restricting the
logarithms of the indices to a short interval involves a range of
rotations, which explains the uniformity needed at the start of
the construction. The number of prime variables needed to enforce
it will be of order $1+\log(L/W)$ in Theorem~\ref{th:main}.

\section{Two examples and the role of the degree}\label{sec:examples}

\subsect{Two nearby integers}
The example on powers of $2$ can be modified to give
cancellation within a dyadic interval. Put $a=\lceil L\rceil$
and $k=\lfloor L/(2\log(a+1))\rfloor$. For large $X$ consider
\[
           P(s)=(a^{-s}+(a+1)^{-s})^k,\qquad
           Q(s)=(a^{-s}-(a+1)^{-s})^k .
\]
The ratio of the largest index to the smallest is
$(1+1/a)^k\le e^{k/a}<2$. All indices used to form
the binomial expansion of each polynomial are distinct, as are
those in the expansion of $(a^{-2s}-(a+1)^{-2s})^k$.
Thus
\[
 \frac{\norm P_{\cH^2}\norm Q_{\cH^2}}{\norm{PQ}_{\cH^2}}
      =\binom{2k}{k}^{1/2}
      =\exp\big((\log 2+o(1))k\big).
\]
Here $k$ has order $L/\log L$. Even adjusting $a$ and $k$
cannot give a larger order by this construction. The width
condition forces $k\le (a+1)\log 2$, and the length condition
forces $k\log(a+1)\le L$. Section~\ref{sec:construction} will
use a growing number of primes. The width restriction will be
imposed \emph{after} taking the powers.

\subsect{A dyadic interval of primes}
If $a$ is supported on primes $\ell>X/2$
up to $X$, then for all $b$ supported on $[1,X]$ we have
\begin{equation}\label{eq:prime}
                 \norm{a*b}_2^2\ge\tfrac12\norm a_2^2\norm b_2^2
                 \qquad (X>4).
\end{equation}
In fact an equality $\ell m=\ell' n$ with $\ell\ne\ell'$ in
this interval and $m,n\le X$ requires $m=\ell'$ and $n=\ell$.
To see the uniform factor $1/2$, restrict first to the part of
$b$ on these primes, denoted by $b'$. It gives outputs disjoint
from the part off them. Write
\[
 D=\sum_\ell |a_\ell b'_\ell|^2,\qquad
 M=\norm a_2^2\norm{b'}_2^2 .
\]
The squared output norm from $b'$ is
$M+|\langle a,b'\rangle|^2-D$, which is at least $M-D$.
The prime squares alone contribute $D$. This proves
\eqref{eq:prime}. Two distinct primes with coefficients
$(1,1)$ and $(1,-1)$ attain equality.

\subsect{Prior estimates}
The polynomial factor problem in a complex Banach space asks
for a lower bound for the uniform norm of a product in terms of
the uniform norms of the factors. Ben\'itez, Sarantopoulos and
Tonge \cite{BST} give the degree-dependent bound used in the
uniform case below. See also the discussion in
\cite[pp.~1--2]{CPR} and the work of Pritsker
\cite{Pritsker} on uniform norms in one variable.
An estimate depending on the total degree of the Bohr lift
has to allow degree $\lfloor\log_2 X\rfloor$ even in
$(X/2,X]$. To distinguish this interval from $[1,X]$ we
will need the location of the monomials in the direction
$(\log\ell)_\ell$.

There is a related distinction for Dirichlet series.
Hedenmalm, Lindqvist and Seip \cite{HLS} identify
multipliers of the Hilbert space of Dirichlet series and
connect them with systems of dilated functions.
Antezana, Carando and Scotti \cite[Theorem~4.4]{ACS}
give a criterion for the Riesz sequence property.
For $1\le p<\infty$ and a fixed Dirichlet polynomial $P$,
Fern\'andez Vidal, Galicer and Sevilla-Peris
\cite[Corollary~19]{FGS} identify the infimum of
$\hf{PQ}$ over the unit sphere of $\cH^p$ with
$\inf_{t\in\R}|P(it)|$. This may be zero already for
$P(s)=1-2^{-s}$. Our question requires uniformity over
both polynomials and a length bound on the test polynomial $Q$.

The small prime argument will use a quantitative approximation
of phases and a lower estimate on a short segment for a function
of restricted spectrum. The propagation of smallness from
subsets of an interval also occurs in the Logvinenko--Sereda
problem, for which see Kovrijkine \cite{Kov}.
We supply both estimates, including the dependence on the number
of phases. Section~\ref{sec:height} compares the coefficient
height bound with a use of Gelfond's inequality in a criterion
of Bonciocat \cite{Bon}.

\section{The cost of the large prime variables}\label{sec:large}

Here $z$ ranges over a finite product of unit circles and
$\norm{\cdot}_p$ refers to Haar probability measure. Put
$\alpha_p=\max(1/p,1/2)$ for finite $p$, and
$\alpha_\infty=0$.

\begin{lem}\label{lem:count}
For a polynomial $F$ with at most $J$ monomials,
\[
                     \norm F_\infty\le J^{\alpha_p}\norm F_p .
\]
\end{lem}
\begin{proof}
Parseval and Cauchy's inequality give the result for $p=2$,
and hence for $2\le p<\infty$. For $p<2$ use also
$\norm F_2^2\le \norm F_\infty^{2-p}\norm F_p^p$.
\end{proof}

\begin{lem}\label{lem:degree}
Let $F,G$ have total degrees at most $m,n$ respectively. For
$0<p\le\infty$ we have
\begin{equation}\label{eq:degree}
 \norm{FG}_p\ge\frac{m^m n^n}{(m+n)^{m+n}}\norm F_p\norm G_p
                  \ge 2^{-m-n}\norm F_p\norm G_p ,
\end{equation}
where $0^0=1$.
\end{lem}
\begin{proof}
The first bound for $p=\infty$ is the two-factor inequality of
\cite{BST} applied to a complex polydisc. We give an averaging
argument for all $p$. We can assume $m,n>0$. Homogenize both
polynomials using the same extra variable, replacing $F(z)$
by $u^m F(z/u)$ and $G(z)$ by $u^n G(z/u)$. All three norms
are unchanged by Haar invariance. Continue to write $F,G$
for the resulting homogeneous polynomials.

Take two independent points $z,w$ on the enlarged torus and
$0<a<1$. Put $v(\xi)=az+(1-a)\xi w$. Jensen's inequality for
the mean logarithm on $|\xi|=1$ gives
\[
  \int_{\T}\log|F(v(\xi))G(v(\xi))|\,d\xi
    \ge\log\big(a^m(1-a)^n |F(z)G(w)|\big).
\]
Here and below integrals on $\T$ are normalized. For $F$ use
the constant term. For $G$ apply the same inequality to
$\xi^n G(v(1/\xi))$. The bound with zero right-hand product is
understood by continuity after exponentiation.
Take the $p$th power of the geometric mean and bound by the
mean $p$th power. On averaging in $z,w$ the latter is at most
$\norm{FG}_p^p$. Indeed, condition on the coordinatewise
quotients $w_j/z_j$ and on $\xi$. Then $v(\xi)$ is a uniform
rotation in each coordinate of a point in the closed polydisc.
The circular mean of the $p$th power of the modulus of a
holomorphic polynomial is nondecreasing in each radius by
subharmonicity. This proves the first inequality on taking
$a=m/(m+n)$ and the second on taking $a=1/2$ for the
weaker constant. The supremum case follows by taking the
limit.
\end{proof}

\subsect{Two copies of the large prime variables}
Choose $y>2$. Denote the variables at primes $\ell\le y$ by $z$
and the remaining ones by $w$. Set
\[
 F_P(z)=\norm{P(z,\cdot)}_p,\qquad
 M_P=\max_{z\in\T^{\pi(y)}}F_P(z)
\]
and use the analogous definitions for $Q$. We may take
$y\le X$. Every monomial of either polynomial has degree at
most $L/\log y$ in $w$. By Lemma~\ref{lem:degree} for fixed $z$,
\begin{equation}\label{eq:separate}
      \hf{PQ}\ge \exp\left(-\frac{2L\log 2}{\log y}\right)
                                \norm{F_P F_Q}_p.
\end{equation}
To estimate the last norm by a maximum, apply
Lemma~\ref{lem:count} in $z$ to $P(z,w)Q(z,w')$ with $w,w'$
\emph{independent}. The number of monomials in $z$ is at
most $J=(1+2L/\log 2)^{\pi(y)}$. Evaluate at a maximizer of
$F_P F_Q$ and integrate in $w,w'$ to conclude
\begin{equation}\label{eq:finite}
 \norm{F_P F_Q}_p\ge J^{-\alpha_p}\max_z F_P(z)F_Q(z).
\end{equation}
For $p=\infty$ the statement is exact. We have
$M_P M_Q\ge\hf P\hf Q$. We now need a point where both partial
norms retain a substantial part of their respective maxima.

\section{Moving the small prime phases}\label{sec:small}

We first give the time required to visit a small box of phases.
The estimate in the exponent of $T$ will matter for
Theorem~\ref{th:constants}. Angles are measured in radians and
$|u|_{2\pi}$ denotes distance to $2\pi\Z$.

\begin{lem}\label{lem:rotation}
For all sufficiently large $y$ put
\[
        \rho=(\log y)^{-2},\qquad T=\exp(y(\log y)^6).
\]
Given arbitrary real $\theta_\ell$ at primes $\ell\le y$,
there is a real $t_0$ with $|t_0|\le T$ such that
\[
       |t_0\log\ell-\theta_\ell|_{2\pi}\le\rho/64
                         \qquad(\ell\le y).
\]
\end{lem}
\begin{proof}
Put $h=\rho/64$, $m=\lceil 2\log y\rceil$,
$A_0=\lceil 100/h\rceil$, and take the nonnegative polynomial
\[
         K(u)=\left|\frac1{A_0}\sum_{j=0}^{A_0-1}e^{iju}\right|^{4m}.
\]
It has nonnegative Fourier coefficients summing to one.
Write $I$ for its mean. On $|u|\le1/(A_0m)$ the modulus
before raising to the power $4m$ is at least
$\cos(1/m)$, so $I\gg 1/(A_0m)$. Moreover
\[
         \int_{-\pi}^{\pi}K(u)
              \left|\frac{2\sin(u/2)}{2\sin(h/2)}\right|^{2m}
                   \frac{\dd u}{2\pi}\le (1/8)^{2m}.
\]
Indeed the geometric sum divided by $A_0$ has modulus at most
$\min(1,1/(A_0|\sin(u/2)|))$, and $A_0\sin(h/2)>8$.
Consequently the polynomial in $r=\pi(y)$ angles
\[
  \left(1-\sum_{\ell\le y}
                \left(\frac{\sin(u_\ell/2)}{\sin(h/2)}\right)^{2m}\right)
              \prod_{\ell\le y}K(u_\ell)
\]
has constant term at least $I^r/2$ for large $y$ and is
nonpositive outside the desired box. Sums and products over
$\ell$ here are over primes. The factor in parentheses lets us
use only $O(mA_0)$ frequencies per coordinate even when $r$ grows.

The sum of the moduli of the Fourier coefficients is at most
$1+r\sin(h/2)^{-2m}$. On putting
$u_\ell=t\log\ell-\theta_\ell$, each nonconstant frequency is
$\log(a/b)$ with distinct positive integers $a,b\le y^{3mA_0r}$.
This follows from unique factorization and the degree bound
$3mA_0$ in each variable. Its absolute value is at least
$y^{-3mA_0r}$. Hence the error in replacing the average over
$[-T,T]$ by the constant term is at most
\[
          T^{-1}y^{3mA_0r}\big(1+r\sin(h/2)^{-2m}\big)<I^r/2
\]
for large $y$, since $3mA_0r\log y=O(y(\log y)^4)$.
The average is positive, which proves the assertion.
\end{proof}

\subsect{A short segment at a positive height}
A visit to the box will give an interval of acceptable times.
The next lemma limits the decrease in logarithmic norm
that can persist throughout such an interval.

\begin{lem}\label{lem:segment}
Let $f$ be subharmonic in a neighbourhood of $|z|\le10T$,
where $T\ge 2$. Suppose $f(0)=0$ and $f(z)\le W|\Imag z|$.
Let $E\subset\{|z|\le2T\}$ be a closed line segment of length
$2\tau$ with $0<\tau\le1$. Then
\[
              \max_E f\ge-C TW\log(2T/\tau)
\]
with an absolute constant $C$.
\end{lem}
\begin{proof}
Let $\mu$ be normalized length measure on $E$ and set
\[
       V(z)=\int_E\log\frac{4T}{|z-w|}\dd\mu(w).
\]
This potential is continuous, harmonic off $E$, nonpositive
on the outer circle and at least $\log 2$ at zero.
Continuity follows by cutting off the singularity at distance
$\eta$, with a uniform integral error $O(\eta/\tau)$ for
$\eta<\tau$. On $E$, direct integration gives
$V\le 1+\log(4T/\tau)=B_0$. If $f\le -b$ on $E$ for some
$b>0$, then
\[
                   f-10TW+(b/B_0)V\le0
\]
on the boundary of the slit disc, and hence inside. Evaluation
at zero gives $b\log 2\le10TW B_0$. If the slit contains zero
the result is immediate.
\end{proof}

\subsect{Logarithms of partial norms}
We use two elementary facts, spelling them out for $p<1$.
If a polynomial in torus variables has coefficients holomorphic
in one complex parameter, the logarithm of its $L^p$ norm is
subharmonic in that parameter, allowing $-\infty$ at zeros.
For a finite sum of $p$th powers this follows from convexity
and coordinatewise monotonicity of the log-sum-exp function
applied to the logarithms of the moduli multiplied by $p$.
Regularize the logarithms by replacing $|a|$ by
$(|a|^2+\varepsilon)^{1/2}$. The finite sums then pass to
Haar integrals by locally uniform approximation and the
regularizations decrease to the asserted logarithm.
For the supremum take a maximizer at the centre of any
circle and use the sub-mean inequality there.

We also use the maximum principle in a half-plane for a
subharmonic function bounded above, continuous up to the
finite boundary in the extended sense, with nonpositive
boundary values. Map to the unit disc and use the sub-mean
inequality at any chosen point mapped to zero. Reverse Fatou
applies because of the upper bound. The single point
corresponding to infinity has measure zero.

\section{A common point for the two norms}\label{sec:lower}

We keep $F_P,M_P$ from Section~\ref{sec:large}. We now
allow the small prime coordinates to range over the closed
polydisc. Write $\ell^{it}$ in a vector argument for
coordinatewise multiplication by this quantity at prime
$\ell$. The ranges of primes in the two groups are always
$\ell\le y$ and $y<\ell\le X$.

\begin{prop}\label{prop:align}
With the parameters of Lemma~\ref{lem:rotation} and
$\tau=\rho/(64\log y)$, we have
\begin{equation}\label{eq:common}
 \max_{z\in\T^{\pi(y)}} F_P(z)F_Q(z)
   \ge M_P M_Q\exp\big(-4\rho L-C TW\log(2T/\tau)\big)
\end{equation}
if $P$ has width at most $W$. There is no width condition on $Q$.
\end{prop}
\begin{proof}
We first choose the desired small prime phases using $Q$.
Put $r_\ell=\ell^{-\rho}$ and let $M_{Q,r}$ be the maximum
of $F_Q$ on the torus of these radii. Then
\begin{equation}\label{eq:inner}
                       M_{Q,r}\ge e^{-\rho L} M_Q .
\end{equation}
In fact, from a maximizer $\zeta$ for $M_Q$ consider
\[
  \log\norm{e^{-iLt}Q((\zeta_\ell\ell^{it})_{\ell\le y},\cdot)}_p
                           \qquad(\Imag t\le\rho).
\]
Each monomial has frequency in $[-L,0]$ after modulation, so
this subharmonic function is bounded above in the half-plane.
Its boundary values are at most $\rho L+\log M_{Q,r}$.
The maximum principle at zero proves \eqref{eq:inner}.
Let $x$ attain $M_{Q,r}$.

\subsect{Moving the first factor}
Choose a maximizer $\xi$ for $M_P$. Let $[u,u+W]\subset[0,L]$
contain the logarithms in the support of $P$. To use the
width, rotate the large variables as well. Define
\[
 f(t)=\log\frac{
   \norm{e^{-iut}P((\xi_\ell\ell^{it})_{\ell\le y},
                         (w_\ell\ell^{it})_{\ell>y})}_{p,w}}{M_P}.
\]
It is subharmonic, with $f(0)=0$ and $f(t)\le0$ on the real
line by Haar invariance in $w$. Now every frequency lies in
$[0,W]$. In the upper half-plane $f$ is bounded above.
In the lower half-plane $f(t)+W\Imag t$ is bounded above,
as one sees by modulating at the other end of the interval.
The maximum principle therefore gives
\[
                         f(t)\le W|\Imag t|.
\]
Had we rotated only the small coordinates, the logarithms of
the corresponding parts of two nearby integers could have
been far apart.

Apply Lemma~\ref{lem:rotation} to the arguments of
$x_\ell/\xi_\ell$. For $|\sigma-t_0|\le\tau$ and
$t=\sigma+i\rho$ we then have
\[
              \max_{\ell\le y}|\xi_\ell\ell^{it}-x_\ell|
                                                \le \rho/32 .
\]
This horizontal segment is contained in $|t|\le2T$. Choose
$t$ there by Lemma~\ref{lem:segment} and put
$x'_\ell=\xi_\ell\ell^{it}$. Removing the modulation costs
at most $e^{\rho L}$ and restoring the radii of the large
variables to one can only increase the norm. Thus
\begin{equation}\label{eq:secondpoint}
       \log(F_P(x')/M_P)\ge -\rho L-C TW\log(2T/\tau).
\end{equation}

\subsect{From neighbouring points to one point}
For $|v|\le 2$ set $z(v)=x+v(x'-x)$. These points remain
in the polydisc since $1-2^{-\rho}\ge\rho/2$ for
$0\le\rho\le1$. Both logarithms
\[
        \log(F_P(z(v))/M_P),\qquad \log(F_Q(z(v))/M_Q)
\]
are subharmonic and nonpositive by the maximum principle in
each coordinate. They are integrable on $|v|=2$. Indeed,
a nonzero polynomial coefficient in $w$ has only finitely many
zeros as a function of $v$, and its modulus is controlled by
the partial norm up to a finite factor by Lemma~\ref{lem:count}.
The mean of the second on $|v|=2$ is at
least its value at zero. The mean of the first is at least
three times its value at $1$, since the Poisson kernel seen
from $1$ on this circle has density at least $1/3$ relative to
normalized arc length. Add these bounds and apply
\eqref{eq:inner} and \eqref{eq:secondpoint}. The maximum of
the product on the polydisc is attained on its distinguished
boundary by separate subharmonicity of the sum of logarithms.
This gives \eqref{eq:common}.
\end{proof}

\subsect{Choice of the prime cutoff}
Combining \eqref{eq:separate}, \eqref{eq:finite} and
\eqref{eq:common} gives, for $p\ge p_0$,
\begin{equation}\label{eq:cost}
 \log\frac{\hf P\hf Q}{\hf{PQ}}
 \le \frac{2L\log2}{\log y}+
 4\rho L+C TW\log(2T/\tau)+O_{p_0}(y\log L).
\end{equation}
Recall $A=\log R$. If $A$ is below a sufficiently large
absolute constant, \eqref{eq:degree} on all variables gives
$O(L)$, which suffices. For larger $A$ take
\[
                    y=\frac{A}{(\log A)^8}.
\]
Then $\log y\sim\log A$ as $A\to\infty$ and
$\log T\le A/(\log A)^2$. In particular
$TW\log(2T/\tau)=o(L/\log A)$ as $A\to\infty$.
It suffices to treat $W>1/X$, so $A<L+\log L$.
Since $A/(\log A)^7$ is increasing for large $A$,
$y\log L=o(L/\log A)$ uniformly in this range.
This proves the upper bound in \eqref{eq:two} for the Hardy
norms and gives the upper constant in \eqref{eq:constants}
whenever $A\to\infty$.

\subsect{Coefficient height}
Choose indices attaining $\Ht(P)$ and $\Ht(Q)$ and set to
zero every variable outside the prime divisors of their
product. This restriction preserves the two input heights,
commutes with multiplication and can only decrease the
output height. A monomial in the restricted product has
index at most $X^2$. There are at most
\begin{equation}\label{eq:smoothcount}
                       \exp(O(L/\log L))
\end{equation}
such monomials. Indeed at primes up to $\sqrt L$ there are
at most $(1+2L/\log 2)^{\sqrt L}$ choices. Above $\sqrt L$
the number of available primes and the sum of the exponents
are both at most $4L/\log L$. The remaining count is at most
a binomial coefficient with top index $\le 8L/\log L$.
Apply the $\cH^2$ bound to the restricted product.
Each input norm dominates its height, and the output norm
is at most its height times the square root of
\eqref{eq:smoothcount}. This proves both asserted upper bounds
for $\Ht$, since $B=O(\log L)$ for $W>1/X$ and
$B=o(\log L)$ under the extra assumption on $A$ in
Theorem~\ref{th:constants}.

\section{Restricting two powers to the same interval}\label{sec:construction}

We now construct pairs with small product. Denote the first $d$
primes by $\ell_1,\ldots,\ell_d$. We will take $k\ge2$ with
$k\log\ell_d\le L$. Given numbers $\omega_j$ of modulus one put
\[
  U_t(z)=\frac1d\sum_{j=1}^d \ell_j^{it}z_j,\qquad
  V_t(z)=\frac1d\sum_{j=1}^d\omega_j\ell_j^{it}z_j .
\]
We first show how an estimate uniform in the difference of the
two times gives a pair with restricted support.

\begin{lem}\label{lem:filter}
Assume that for $z\in\T^d$ and $|t-s|\le256k/W$ we have
\begin{equation}\label{eq:uv}
                      |U_t(z)V_s(z)|\le \beta,\qquad
                                       1/4\le\beta\le1.
\end{equation}
There are two Dirichlet polynomials $P,Q$ of length at most
$X$, supported on the same set of at most
$J=\binom{k+d-1}{d-1}$ indices of width at most $W/4$, with
coefficients $a_n=|b_n|$, for which
\begin{align}
  \norm P_{\cH^\infty}=\norm Q_{\cH^\infty}
          &\ge 1/(2L),\label{eq:input}\\
             \norm{PQ}_{\cH^\infty}
          &\ll (k/W)^2\beta^k .                                  \label{eq:output}
\end{align}
If the $\omega_j$ are signs both polynomials have real
coefficients. The largest index is at most $\ell_d^k$.
\end{lem}
\begin{proof}
Put $h=W/(8k)$. Take for $\psi$ the density of the sum of
$k$ independent uniform variables on $[-h,h]$. This is a continuous
nonnegative function supported on $[-W/8,W/8]$. With
$\widehat\psi(t)=\int\psi(x)e^{-itx}\dd x$ we have
\[
     \widehat\psi(t)=
       \left(\frac{\sin(Wt/(8k))}{Wt/(8k)}\right)^k,\qquad
     \int_\R|\widehat\psi(t)|\dd t\ll k/W .
\]
The same integral over $|t|>128k/W$ is $\ll(k/W)16^{-k}$.
These bounds follow by integrating $\min(1,|u|^{-k})$
with $u=Wt/(8k)$.

In the expansions of $U_0^k,V_0^k$ multiply the coefficient
at $n$ by $\psi(\log n-a)$, with the same real $a$ for both.
There are at most $J$ monomials of degree $k$. The coefficients
in $U_0^k$ are nonnegative and sum to one. The new sum of
these coefficients integrates to one as a function of $a$
and is supported on $[-W/8,L+W/8]$. Choose $a$ so that it is at
least $1/(2L)$. The corresponding coefficients in the second
polynomial have the same moduli, since for fixed $n$ the
multiplier $\prod_j\omega_j^{v_{\ell_j}(n)}$ is the same in
every ordered representation. Rotating $z_j$ by $\bar\omega_j$
recovers the first polynomial, giving \eqref{eq:input}.

Fourier inversion writes the two new polynomials as
\[
   P(z)=\frac1{2\pi}\int_\R\widehat\psi(t)e^{-iat}U_t(z)^k\dd t,
 \qquad
   Q(z)=\frac1{2\pi}\int_\R\widehat\psi(s)e^{-ias}V_s(z)^k\dd s .
\]
For their product use \eqref{eq:uv} on the square
$|s|,|t|\le128k/W$ and the bound one for the linear forms
outside it. This gives \eqref{eq:output}.
\end{proof}

Multiplication of both polynomials by the same Dirichlet
monomial preserves the ratios for all the quantities $N$.
If the largest index is $n_*$, we may put the support in
$(Xe^{-W},X]$ by choosing an integer in
\[
                      ((X/n_*)e^{-3W/4},X/n_*].
\]
Such an integer exists whenever $(X/n_*)\min(1,W)$ is
sufficiently large. This will hold in both applications below.

\subsect{Real signs}
Take
\begin{equation}\label{eq:basicchoice}
  d=\lceil C_1(1+\log R)\rceil,\qquad
  k=\left\lfloor \frac L{2\log\ell_d}\right\rfloor ,
\end{equation}
where $C_1$ is a sufficiently large absolute constant.
By the prime number theorem $\log\ell_d\asymp B$ with
constants allowed to depend on $C_1$, and $k\asymp L/B$.
Choose independent random signs $\omega_j$. At any fixed
time $u$ the probability of
\[
       \left|d^{-1}\sum_j\omega_j\ell_j^{iu}\right|>1/3
\]
is at most $4e^{-c_1d}$ for an absolute $c_1>0$, by
Hoeffding's inequality \cite{Hoeffding} on the real and
imaginary parts. The derivative has modulus at most
$\log\ell_d$. A mesh of step $1/(10\log\ell_d)$ on
$|u|\le256k/W$ needs $O(1+R)$ points. Thus some choice of
signs gives
\[
             \max_{|u|\le256k/W}
                 \left|d^{-1}\sum_j\omega_j\ell_j^{iu}\right|
                                      \le1/2 .
\]
The two unit vectors defining $U_t,V_s$ on $z/\sqrt d$
then have Gram matrix with largest eigenvalue at most $3/2$.
Hence $|U_t|^2+|V_s|^2\le3/2$, and \eqref{eq:uv}
holds with $\beta=3/4$.

\subsect{Cost of converting the norms}
We have $n_*\le X^{1/2}$ in this application. For large $X$
the required shift of the support is possible uniformly in
\eqref{eq:range}. Set $\alpha=\max(1,1/p_0)$.
By Lemma~\ref{lem:count} and the elementary bound
$\norm P_{\cH^\infty}\le J\Ht(P)$, the pair in
Lemma~\ref{lem:filter} satisfies
\begin{equation}\label{eq:lowerexample}
   \log\frac{N(P)N(Q)}{N(PQ)}
    \ge k\log(1/\beta)-2\alpha\log J
                   -2\log(2L)-2\log^+(k/W)-O(1),
\end{equation}
where $\log^+ u=\max(0,\log u)$. Each output quantity is
bounded by the uniform norm, also for the height by coefficient
extraction.
From \eqref{eq:range} and \eqref{eq:basicchoice},
\[
  d/k=O_{C_1}(c_0)+o(1),\qquad
        k^{-1}\log^+(k/W)=O_{C_1}(c_0)+o(1).
\]
Indeed $k\gg_{C_1} L/\log L$ and
$\log R\le c_0L/\log L+\log L$. Also
$\log J\le d\log(e(1+k/d))$.
Take $c_0$ sufficiently small after $C_1,p_0$ are fixed.
The right-hand side of \eqref{eq:lowerexample} is at least
$\tfrac12 k\log(4/3)$ for all sufficiently large $X$.
This completes the proof of Theorem~\ref{th:main}.

\section{Constants when the loss is subpolynomial}\label{sec:constants}

To prove the lower bounds of Theorem~\ref{th:constants}
assume $A\to\infty$ and $A\log A=o(L)$. We can spend almost
the whole length on taking powers, while letting $d/A$ tend
slowly to infinity. Put
\[
  D_0=\min\left((\log A)^4,\sqrt{\frac{L}{A\log A}}\right),
  \qquad d=\lceil A D_0\rceil,\qquad
  \epsilon=D_0^{-1/4},
\]
\[
  E=\sqrt{L(1+A)},\qquad
  k=\left\lfloor \frac{L-E}{\log\ell_d}\right\rfloor .
\]
Then $\log\ell_d\sim\log A\sim B$ by the prime number theorem,
$E=o(L)$ and $k\sim L/B$. We have $d/k=o(1)$ and
$\log J=o(k)$. The largest index $n_*$ before the shift is
at most $X e^{-E}$ and $E/A\to\infty$, so the shift is
possible even if $W=L e^{-A}$ tends to zero.
Also $\log^+(k/W)\le A+O(1)=o(k)$, so all error terms
in \eqref{eq:lowerexample} are $o(k)$.

For real signs, use the same proof as in
Section~\ref{sec:construction} with threshold $\epsilon/2$
and mesh of step $\epsilon/(4\log\ell_d)$. The number of
points is $O(1+R/\epsilon)$, since $k\log\ell_d\le L$,
and $\epsilon^2d/A\to\infty$. We can therefore take
$\beta=(1+\epsilon)/2$, giving the constant $\log 2$
with $|b_n|=a_n$.

\subsect{Uniform phases}
Choose instead $\omega_j$ independently and uniformly on
the unit circle. We claim that we can arrange
\begin{equation}\label{eq:phaseavg}
 \sup_{\substack{|u|\le256k/W\\\theta\in\R}}
       \frac1d\sum_{j\le d}|1+e^{i\theta}\omega_j\ell_j^{iu}|
                                    \le \frac4\pi+\epsilon.
\end{equation}
The mean at fixed $u,\theta$ is $4/\pi$ by integrating
$2|\cos(v/2)|$ on one period. The variables are bounded
by two, so the probability of exceeding the mean by
$\epsilon/2$ is at most $e^{-c\epsilon^2 d}$. Use steps
$\epsilon/(8\log\ell_d)$ in time and $\epsilon/8$ in the
angle modulo $2\pi$. This costs $O(1+R/\epsilon^2)$
points. The triangle inequality controls the variation
between them, giving \eqref{eq:phaseavg}.

Choose $\theta$ to align $U_t(z)$ and $e^{i\theta}V_s(z)$.
For $|t-s|\le256k/W$ their sum in modulus is at most
$4/\pi+\epsilon$ by \eqref{eq:phaseavg}. Hence we can use
\[
                      \beta=(2/\pi+\epsilon/2)^2 .
\]
Equations \eqref{eq:uv}--\eqref{eq:lowerexample} give
the first constant of \eqref{eq:constants}.

\subsect{Returning to real coefficients}
For the pair obtained with uniform phases, let $Q^*$
denote the polynomial with conjugate coefficients and set
\[
           Q_\theta=(e^{i\theta}Q+e^{-i\theta}Q^*)/2 .
\]
At a point $z$ attaining the uniform norm of $Q$, the mean of
$|Q_\theta(z)|^2$ in $\theta$ is
$(|Q(z)|^2+|Q^*(z)|^2)/4$.
Choose an angle giving $|Q_\theta(z)|>\tfrac13|Q(z)|$ and
avoiding the finitely many angles modulo $2\pi$ where a
nonzero coefficient becomes zero. The new coefficients are
real. Since $P$ has real coefficients, $PQ^*=(PQ)^*$ and
the uniform norm of $P Q_\theta$ is at most that of $PQ$.
The monomial count is unchanged. The proof of
\eqref{eq:lowerexample} thus applies to this single real pair
for every $N$, with an additional loss at most $\log 3$.
This completes the proof of Theorem~\ref{th:constants}.

\section{Dilation sums on the circle}\label{sec:applications}

Let $Z$ be a trigonometric polynomial of mean zero on
$\R/\Z$, with coefficients $z_j$ supported on
$0<|j|\le X$. Consider the operator
\[
           T_c Z(\theta)=\sum_{d\le X}c_d Z(d\theta).
\]
Its Fourier coefficient at a nonzero $k$ equals
$\sum_{d\mid k}c_d z_{k/d}$. Applying Theorem~\ref{th:main}
at $p=2$ separately on each sign gives
\begin{equation}\label{eq:dilation}
    \norm{T_c Z}_2\ge
             \exp(-CL/B)\norm c_2\norm Z_2
\end{equation}
when the $\log d$ in the support of $c$ lie in an interval
of length $0<W\le L$. Zero coefficients on
one entire sign cause no difficulty. Conversely any pair of
sequences in that theorem gives a trigonometric example by
using just the positive frequencies. Thus for $W$ in \eqref{eq:range} the loss in
\eqref{eq:dilation} is optimal in logarithmic order.

\subsect{What happens to repeated factors}
For some supports an exact identity gives more information.
For arbitrary finite $c$ one has
\begin{equation}\label{eq:reduced}
    \norm{T_c Z}_2^2
      =\sum_{g\ge1}\sum_{\substack{l\in\Z\setminus\{0\}\\(l,g)=1}}
               \left|\sum_{a\ge1}\bar c_{ga} z_{al}\right|^2 .
\end{equation}
Indeed a term on the left has $dj=ek$ and weight
$c_d\bar c_e z_j\bar z_k$. Write $j/e=k/d=l/g$ in lowest
terms with $g>0$. Then $e=ga$, $d=gb$, $j=al$, $k=bl$.
This is a bijection with the terms on the right, with
the same weights.
If $c$ is supported on $D<d\le 2D$ then every summand
with $g$ in that interval has only $a=1$. Consequently
\begin{equation}\label{eq:coprime}
        \norm{T_c Z}_2^2\ge
              \sum_{l\ne0}|z_l|^2\sum_{(d,l)=1}|c_d|^2.
\end{equation}
For $c$ supported on primes in the interval, $D>1$,
this is at least
\[
           \left(\norm c_2^2-\norm c_\infty^2
                        \frac{\log X}{\log D}\right)\norm Z_2^2.
\]
Only the sum over $l$ for $g=1$ remains in \eqref{eq:reduced} in
addition to the prime terms. In particular a cancellation of
the full diagonal by the terms with two distinct primes is
impossible for a long list of such primes of comparable
coefficient size, with $D$ a fixed positive power of $X$.
For general dyadic supports the right side of
\eqref{eq:coprime} may vanish, for instance if all indices
on both sides are even. Equation \eqref{eq:dilation} still
applies.

\subsect{Sampling at reduced fractions}
Here is the distinction between the norm and a sum that
motivates it. For a finite set of denominators $q$ coprime
to all $d$ in the support of $c$, let $V_q$ be any functions
on the units modulo $q$. By changing $v$ to $du$ in the
corresponding term,
\begin{equation}\label{eq:sample}
 \sum_q\sum_{v\bmod q}^{*} Z(v/q)
             \sum_d c_d V_q(v/d)
             =\sum_q\sum_{u\bmod q}^{*}V_q(u)\,T_cZ(u/q).
\end{equation}
The star denotes units and division in $V_q$ is modular.
For example, consider the inverse sums
\[
           V_q(v)=\sum_{(f,q)=1} b_f e_q(A_q v/f),
          \qquad e_q(x)=\exp(2\pi i x/q).
\]
Here the separated factor $d$ comes from the coefficient $c*b$
in the inner sum on the left.
If $q\le S$ and $Y=T_c Z$, Cauchy's inequality on the right
of \eqref{eq:sample} uses a second factor whose square satisfies
\[
       \sum_q\sum_u^* |Y(u/q)|^2
               \ll S^2\norm Y_2^2+S^{-2}\norm{Y'}_2^2 .
\]
To see this take disjoint intervals of radius $1/(4S^2)$
about the reduced fractions. Use the average of $|Y|^2$ on
each interval and the integral of $2|YY'|$, then sum and
apply Cauchy's inequality. By \eqref{eq:dilation}, for
dyadic $c$ the first term in this upper bound already costs
at least $S^2 X^{-o(1)}\norm c_2^2\norm Z_2^2$.
Thus this step by itself cannot give a power saving over
that scale by cancellation between dilations. The discrete
sample and its pairing with the $V_q$ can be much smaller.

\section{The last coefficients and an irreducibility criterion}\label{sec:height}

The degree estimate of Section~\ref{sec:large} has another
application. For a nonzero Dirichlet polynomial $F$ let its
last index be the largest $n$ for which its coefficient at
$n$ is nonzero. We use Bonciocat's convention
\cite[p.~6]{Bon} that irreducibility over the integers here
excludes products of two nonconstant Dirichlet polynomials
with integer coefficients. There is no condition on the
content.

Let the last index $n$ be composite, let $p_*$ be its least
prime divisor and put $D=n/p_*$. Write $H=\Ht(F)$. In
\cite[Theorem~6.2]{Bon}, when $|F(-t)|=Pq$ with $P$ prime
and $q$ a positive integer, a sufficient condition for
irreducibility is
\begin{equation}\label{eq:bon}
 t>D\log\left(DqH(n/2)^{a k}\right),\qquad
       a=1+\tfrac12\log_3(\log_2 12),
\end{equation}
where $k$ counts the primes dividing at least one index
in the support of $F$. The factor depending on $k$ comes from a global height
estimate using Gelfond's inequality
\cite[(33)--(36)]{Bon}, for which see also \cite{Mahler}.
Bonciocat \cite[Remark~6.3]{Bon} suggests
improving either the sum of powers or the height bound.
We remove the dependence on $k$ and separate $q$ from the
height by estimating just the coefficients close to the
last index of a factor.

\begin{thm}\label{th:integer}
Let $F$ have integer coefficients and $D\ge2^{20}$. If for
an integer $t$ one has
\[
 t\ge\frac{\log(1+H)}{\log(D/(D-1))},\quad
      |F(-t)|=Pq,\quad
      P\ \text{prime},\quad q\in\N,\quad 1\le q<2^t-H,
\]
then $F$ is irreducible in the above sense.
\end{thm}

For fixed $q,H$ the sufficient size of $t$ here is linear
in $D$. The first condition is equivalent to
$(1-1/D)^t\le1/(1+H)$. For $D\ge2^{20}$ both new conditions
follow from \eqref{eq:bon}, which also covers smaller $D$.
Indeed \eqref{eq:bon} implies $t>D\log(DqH)$ and
$2^t>DqH\ge q+H$.

\begin{lem}\label{lem:last}
Suppose $F=GH_1$ with integer coefficients, with last indices
$d,b$ for the factors. Write $g_i,h_j$ for their coefficients.
Then $n=db$ and
\begin{align}
  \Ht(G)\Ht(H_1)&\le n^{3/2} H,\label{eq:global}\\
  |g_k|&\le H\qquad (1\le k\le d,\ b(d-k)^3<k^2).
                                                 \label{eq:last}
\end{align}
\end{lem}
\begin{proof}
The last coefficient is $g_d h_b$. The total degrees of the
two Bohr lifts are at most $\log_2 d,\log_2 b$. Hence
Lemma~\ref{lem:degree} gives
\[
 \Ht(G)\Ht(H_1)\le\norm G_{\cH^2}\norm{H_1}_{\cH^2}
                   \le n\norm F_{\cH^2}\le n^{3/2}H.
\]

In fact the first inequality above also gives
\[
          \Ht(G)\Ht(H_1)\le n\exp(O(\log n/\log\log n))H
\]
for large $n$. As in \eqref{eq:smoothcount}, retain just
the variables in two indices attaining the input heights,
then apply the degree estimate and count the remaining
monomials of $F$ to bound its Euclidean norm.

Put $u=d-k$. If the coefficient of $F$ at $kb$ equals
$g_kh_b$, we are done. Otherwise there is a pair
$i>k$, $j<b$ with $ij=kb$ and $g_i h_j\ne0$. Use the
index $kj$ instead. We claim that $kj$ has only one
factorization in the rectangle with sides $d,b$.
Indeed, another pair $i'j'=kj$ in this rectangle would have
$i'\ne k$ and
\[
        i'\ge kj/b=k^2/i\ge k-u,\qquad ii'j'=bk^2 .
\]
Thus $1\le|i'-k|\le u$ and $1\le i-k\le u$, so
$(ii',k)\le(i,k)(i',k)\le u^2$. To use both original
factorizations, first cancel a common divisor in $i'\mid kj$,
then multiply by $i$ and use $ij=kb$. This gives
\[
        i'\mid(i',k)j,\qquad
        ii'\mid(i',k)kb,\qquad
        ii'\mid(ii',k)(i',k)b .
\]
In particular $k^2\le ii'\le u^3 b$, a contradiction.
The coefficient at $kj$ is $g_k h_j$, proving
\eqref{eq:last} since $h_j$ is a nonzero integer.
\end{proof}

Without a restriction on $b$ there may be two successive
collisions even at $u=1$. Take $d=k+1$, $b=d^2$ and $j=kd$.
Then $kb=dj$ and $kj=dk^2$.

\begin{lem}\label{lem:value}
Suppose $F$ has integer coefficients, $D\ge2^{20}$ and
$t\in\Z$ satisfies $(1-1/D)^t\le1/(1+H)$.
In any factorization $F=GH_1$ into
two nonconstant Dirichlet polynomials over the integers,
\begin{equation}\label{eq:tbound}
  |G(-t)|\ \ge\ M_t,\qquad
  M_t=\max\left(2^t-H,\frac{p_*^t}{16D(1+H)}\right).
\end{equation}
\end{lem}
\begin{proof}
Use the notation of Lemma~\ref{lem:last}.
Then $p_*\le d,b\le D$ and $n\le D^2$. We have
\begin{equation}\label{eq:lasttest}
          1\le |g_d|\le |G(-t)|/d^t+
                   \sum_{u=1}^{d-1}|g_{d-u}|(1-u/d)^t .
\end{equation}
We have $|g_1|\le H$, since for the least index $j$
with $h_j\ne0$ the coefficient at $j$ of $F$ is $g_1h_j$.
Thus $d=2$ gives $|G(-t)|\ge 2^t-H$. In this case $p_*=2$
and $2^{t-1}\ge H$, so this proves \eqref{eq:tbound}.

Suppose $d\ge3$. Put $r=1/(1+H)$. We have
\[
  t\ge(D-1)\log(1+H),\qquad (1-1/d)^t\le r.
\]
Let $J=4\log_2 D+10$. We have $J^3<(9/10)D$ at $D=2^{20}$
and $J^3/D$ decreases thereafter. Also $J<D/20$.
For $u<dJ/D$ we have $k=d-u>19d/20$ and
\[
            bu^3\le nd^2 J^3/D^3\le d^2 J^3/D<k^2 .
\]
Hence \eqref{eq:last} applies to these terms. For $u\ge dJ/D$
the first weight is at most $e^{-tJ/D}\le r^{J-1}$
and successive weights have ratio at most $r$. By
\eqref{eq:global} the cost of this tail is at most
\[
               2D^3 H r^{J-1}\le 2D^3 r^{J-2}
                       \le \frac{r}{64D}.
\]

The range $1\le u<dJ/D$ contributes at most
\[
      H\sum_{u\ge1}r^u-Hr^2\left(1-e^{-t/(d-1)^2}\right)
                    \le1-\frac{r}{10D}.
\]
Indeed use $(1-u/d)^t\le r^u$ with a saving at $u=2$ from
\[
      1-2/d=(1-1/d)^2\big(1-1/(d-1)^2\big).
\]
Here $Hr\ge1/2$ and $t/(d-1)^2\ge(\log 2)/(D-1)$.
Use also $1-2^{-x}\ge x/2$ for $0\le x\le1$ by concavity.
The majorant covers a range omitting $u=2$.
Since $1/10-1/64>1/16$, \eqref{eq:lasttest} gives
$|G(-t)|\ge d^t r/(16D)$. This is at least $p_*^t r/(16D)$
and exceeds $2^t$, since
\[
  (2/3)^t\le r^{(D-1)\log(3/2)}<r/(16D).
\]
This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:integer}]
As in \cite[proof of Theorem~6.2]{Bon}, one of the two integer
values at $-t$ is divisible by $P$, so the other has modulus
at most $q$. This contradicts Lemma~\ref{lem:value}.
\end{proof}

\subsect{Prime powers}
We combine Lemma~\ref{lem:value} with the admissible-divisor
condition of A.~I.~Bonciocat, N.~C.~Bonciocat, Bugeaud and
Cipu \cite[Definition~1.1]{BBC}. In the Gaussian case,
Bhattacharjee \cite[Definition~4.8 and Theorem~4.9]{Bhat}
uses the smaller of the derivative valuation and half the
given exponent rounded down. We use this comparison with all
the partial derivatives to extend the Dirichlet polynomial
test of \cite[Theorem~6.7]{Bon}.
With $F(s)=\sum f_j j^{-s}$ put, for each prime $\ell\le n$,
\[
      D_\ell F=\sum_{j\le n}v_\ell(j) f_j (j/\ell)^t ,
\]
where the terms with $\ell\nmid j$ are omitted. These are
the partial derivatives of the Bohr lift at $(\ell^t)_\ell$.

\begin{cor}\label{cor:power}
Under the hypotheses of Lemma~\ref{lem:value} on $F,D,t$, suppose
$|F(-t)|=P^a q$, where $P$ is prime and $a,q$ are positive
integers. Put
\[
          J_P=\gcd\big(P^{\lfloor a/2\rfloor},
                          (D_\ell F)_{\ell\le n}\big).
\]
If $qJ_P<M_t$, then $F$ is irreducible.
\end{cor}
\begin{proof}
In a factorization let $e\le e'$ be the $P$-adic valuations
of the two values. By the product rule $P^e$ divides all
the displayed derivatives. Write $J_P=P^j$. If
$j<\lfloor a/2\rfloor$, then $e\le j$ and $e'\ge a-j$.
For $j=\lfloor a/2\rfloor$ the same conclusion for $e'$
follows from $e+e'\ge a$. Thus one factor value has
modulus at most $qP^j$, contradicting \eqref{eq:tbound}.
\end{proof}

In the notation of \cite[Theorem~6.7]{Bon}, the irrationality
of the positive $P$th root of $\prod_i i^{f_i i^t}$ means
that some $\ell^t D_\ell F$ is not divisible by $P$, by
unique factorization in the positive rationals. This implies
$J_P=1$. When $p_*>2$, the second term defining $M_t$ gives
a further improvement in the allowed size of $q$.

\Needspace{8\baselineskip}
\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
mathematical investigation, proofs, writing, bibliography,
programming and internal reviews.
No part is claimed to have been verified and understood by a human.
The accompanying file \texttt{Packets.lean} proves the local
coefficient bound \eqref{eq:last} (\texttt{Packets.height})
and the arithmetic steps for $d=2$
(\texttt{first\_height} and \texttt{two}). The lemma
\texttt{split\_power} checks the final valuation comparison in
Corollary~\ref{cor:power}.
The program \texttt{packets\_checks.py} tests finite examples
of the dilation formulas and the coefficient argument.
These checks do not cover the analytic estimates.

\Needspace{10\baselineskip}
\begingroup
\fontsize{10pt}{12.4pt}\selectfont

\endgroup

\end{document}